\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,top=1.02in,bottom=1.00in,left=1.12in,right=1.12in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,xcolor,fancyhdr}
\usepackage[unicode]{hyperref}
\definecolor{ink}{HTML}{152F49}
\definecolor{teal}{HTML}{00655E}
\definecolor{muted}{HTML}{455E70}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Sharp reconstruction thresholds for finite group actions and reversible moves},
pdfauthor={Michael J Reale and ChatGPT Astra},pdfsubject={Finite permutation groups and formal verification}}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\sffamily\small\color{muted}\thepage}}
\newtheoremstyle{mathtext}{7pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{mathtext}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\lead}[1]{\par\medskip\noindent{\bfseries\color{teal}#1.}\enspace}
\newcommand{\gen}[1]{d(#1)}
\newcommand{\norm}{\mathrel{\unlhd}}
\newcommand{\Fp}{\mathbb F_2}
\newcommand{\m}{m_k}

\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\ip}[2]{[#1:#2]}

\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\begin{document}
\thispagestyle{opening}
\noindent{\sffamily\small\color{teal}\textbf{GRAVITERRA}\hfill FINITE GROUPS\quad / \quad 2 JANUARY 2027}
\par\vspace{5pt}\noindent{\color{teal}\rule{\linewidth}{.8pt}}
\par\vspace{10pt}
{\raggedright\color{ink}\fontsize{23}{26}\selectfont\bfseries
Sharp reconstruction thresholds for\\
finite group actions and reversible moves\par}
\vspace{10pt}
\noindent{\large\textbf{Michael J Reale, Ph.D.}\textsuperscript{1}\quad and\quad
\textbf{ChatGPT Astra}\ {\small (AI)}}\par
\vspace{3pt}
\noindent{\small\textsuperscript{1}Graviterra\hfill\href{https://orcid.org/0009-0003-7377-4541}{M.\ J.\ Reale\quad ORCID 0009-0003-7377-4541}}
\par\medskip
\begin{quotation}\small
\noindent\textbf{Abstract.}
For \(k\ge1\), consider two nonisomorphic actions of the same finite group on \(n\) points with equal marks at every subgroup generated by at most \(k\) elements. The minimum possible \(n\) is \(\prod_{j=0}^{k}(1+2^j)\).
We give an alternative proof of the lower bound established by Yangcheng Li.
After restricting to a minimal subgroup with unequal marks, we count lifts of generating tuples.
For a finite group \(G\), write \(M(G)=\sum_{K\le G}|\mu(K,G)|\), where \(\mu\) is the subgroup lattice M\"obius function.
If a quotient \(G/N\) can be generated by \(i\) elements but \(G\) cannot, weighted cancellation gives \(M(G)\ge(1+2^i)M(G/N)\).
Iteration along a chief series, using two-generation of finite simple groups, gives the sharp bound.
Our Lean~4 formalization proves the weighted coefficient inequality, the sharp thresholds, the matching examples and the transfer to partial bijections.
\end{quotation}
\vspace{-5pt}
\sect{The counting problem}
A list of group elements tests how many points \emph{all} its entries fix.
The answer is the \emph{mark} \(\card{X^H}\) at the subgroup \(H\) they generate.
Write \(\gen{H}\) for the least number of generators of \(H\), with \(\gen{1}=0\), and put
\[
 s(r)=\prod_{j=0}^{r-1}(1+2^j),\qquad \m=s(k+1).
\]
\begin{theorem}[Finite group actions {\cite[Theorem~4.1, threshold for \(k\ge1\)]{Li}}]\label{th:main}
Let \(k\ge0\). For every finite group \(G\), any two \(G\)-sets of size \(n<\m\) with equal marks at every \(H\le G\) satisfying \(\gen{H}\le k\) are isomorphic.
For every \(n\ge\m\) there are two nonisomorphic actions of the same elementary abelian group with these equal marks.
\end{theorem}
The elementary case \(k=0\) compares only the sizes.
The guarantee is uniform over the acting group. Neither faithfulness nor transitivity is assumed.
\begin{center}
\small\setlength{\tabcolsep}{7.5pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Number of entries \(k\)&1&2&3&4&5&6\\
\midrule
Last guaranteed size&5&29&269&4,589&151,469&9,845,549\\
First possible failure&6&30&270&4,590&151,470&9,845,550\\
\bottomrule
\end{tabular}
\end{center}
\noindent For example, lifting from five to six required generators costs a factor of \(33\). This is the last factor in \(4{,}590\cdot33=151{,}470\).

The key estimate, Theorem~\ref{th:layer}, applies when a quotient requires fewer generators than the group. Every lift of a suitably short generating tuple then generates a proper subgroup. Summing the resulting cancellations gives the factor associated with that quotient.

\clearpage
\sect{Where a disagreement must occur}
Consider two nonisomorphic \(G_0\)-sets \(X,Y\) of size \(n\) satisfying the mark hypothesis of Theorem~\ref{th:main}. Some mark differs. Indeed, descending through the subgroups recovers from all the marks the numbers of points with each exact stabilizer. For a subgroup \(K\), only orbits isomorphic to \(G_0/K\) contribute points with stabilizer exactly \(K\), and each contributes \(\ip{N_{G_0}(K)}{K}\) such points. This determines all orbit multiplicities.

Choose an inclusion-minimal subgroup \(G\le G_0\) with a differing mark. Restrict both actions to \(G\), and exchange them if necessary so that
\(\Delta=\card{X^G}-\card{Y^G}>0\).
Then \(\gen G>k\). For each actual subgroup \(K\le G\), write
\[
 e(K)=\#\{x\in X:G_x=K\}-\#\{y\in Y:G_y=K\}.
\]
The stabilizers here are taken in \(G\). Counting points fixed by \(U\le G\) gives
\begin{equation}\label{eq:cancel}
 \sum_{K\ge U} e(K)=
 \begin{cases}\Delta& U=G,\\0& U<G.\end{cases}
\end{equation}
The absolute discrepancy above \(L\le G\) is
\begin{equation}\label{eq:mass}
 D(L)=\sum_{K\ge L}|e(K)|,\qquad D(1)\le 2n.
\end{equation}
The inequality holds because each point contributes to just one exact stabilizer count, before cancellation.

\lead{Relation to the subgroup M\"obius function}
Let \(\mu\) be the M\"obius function of the subgroup lattice and let
\(M(B)=\sum_{J\le B}|\mu(J,B)|\).
Inverting \eqref{eq:cancel} and using the subgroup correspondence gives
\[
 e(K)=\Delta\mu(K,G),\qquad D(L)=\Delta M(G/L)\quad(L\norm G).
\]
This is precisely the discrepancy in \cite[(4.2)]{Li}. See also Ganz \cite[Lemma~7.3]{Ganz}. Sums include all conjugates individually. We use the signed counts directly so that divisibility information from the actions remains available in the initial step of the induction.

\lead{The change in the proof}
Li \cite[Sections~3.1--3.3]{Li} proves a doubling estimate for certain quotients and analyzes a smallest quotient retaining the generator number. The higher-rank argument uses crown-based powers and estimates for conditional generation. It also gives stronger results about groups away from the minimum.
We work with successive normal subgroups of \(G\) and allow the generator number to change. The next estimate recovers the corresponding product factor at the step where that change occurs.

\clearpage
\sect{A weighted quotient inequality}
For this section \(e\) may be any integer function on the subgroups of a finite group \(G\) whose upper sums vanish at every \(U<G\). Use \(D\) as in \eqref{eq:mass}, without the size bound.

\begin{theorem}[Growth across a quotient]\label{th:layer}
Let \(L\le A\) be normal subgroups of \(G\), and let \(i\) be a nonnegative integer satisfying
\[
 \gen{G/A}\le i<\gen{G/L}.
\]
Suppose \(b\ge1\) is an integer such that \(\ip A{A\cap K}\ge b\) whenever \(K\ge L\) and \(A\nleq K\). Then
\begin{equation}\label{eq:layer}
 D(L)\ \ge\ (1+b^i)D(A).
\end{equation}
In particular one can always take \(b=2\).
\end{theorem}

\begin{proof}
For \(R\ge A\) put
\[
 F(R)=\sum_{\substack{K\ge L\\KA=R}} e(K)|K\cap A|^i.
\]
\emph{At the top.} Choose \(x_1,\dots,x_i\) generating modulo \(A\), padding with identities. For every tuple of lifts \(x_1a_1,\dots,x_ia_i\), with \(a_j\in A\), the subgroup generated together with \(L\) is proper, by the upper bound on \(i\). Sum the zero upper sums at all these subgroups. A contributing \(K\ge L\) must satisfy \(KA=G\). Conversely, for such a \(K\) each coset \(x_j A\) meets \(K\) in exactly \(|K\cap A|\) points. Thus the sum is \(F(G)=0\).

\emph{At each quotient subgroup.} Fix \(A\le V<G\). For \(L\le T\le V\),
\[
 \sum_{\substack{K\ge L\\K\cap V=T}}e(K)=0.
\]
Indeed the upper sums of the left side over \(T\ge U\), for \(L\le U\le V\), are \(\sum_{K\ge U}e(K)=0\). Descending inversion proves the assertion. This is the intersection cancellation in Li \cite[(3.1)]{Li}, applied on the quotient by \(L\). Now \(KA\ge V\) exactly when \((K\cap V)A=V\), and \(K\cap A=(K\cap V)\cap A\). Grouping by \(K\cap V\) therefore gives \(\sum_{R\ge V}F(R)=0\). With \(F(G)=0\), descending again gives \(F(R)=0\) for every \(R\ge A\).

\emph{The cost of cancellation.} In \(F(R)\) the term \(K=R\) has weight \(|A|^i\). Every other \(K\) misses \(A\) and has weight at most \((|A|/b)^i\). The triangle inequality gives
\[
 \sum_{\substack{K\ge L,\ KA=R\\K\ne R}} |e(K)|\ \ge\ b^i |e(R)|.
\]
Add \(|e(R)|\) and sum over \(R\ge A\). The classes partition the subgroups above \(L\).
\end{proof}

\lead{Equality at a single step}
In the unpadded construction of Section~6 take \(G=\Fp^{i+1}\), \(L=1\), and \(A\) a line. Here \(b=2\). The two actions have disjoint sets of exact stabilizers, so \(D(1)=2s(i+1)\). Restricting the sum to \(K\ge A\) preserves codimensions in \(G/A\). Hence \(D(A)=2P_i(1)=2s(i)\), attaining \eqref{eq:layer}. When \(i=0\), only \(K=G\) contributes to \(D(A)\), giving two points on one side and none on the other.

\clearpage
\sect{Quotients and generators}
\lead{Two antecedents of the estimate}
For \(N\norm B\) and \(N\le S\le B\), Bouc's identity \cite[Lemme~19]{Bouc} specializes to
\begin{equation}\label{eq:bouc}
 \sum_{JN=S}\mu(J,B)|J\cap N|^i
 =\mu(S/N,B/N)\sum_{JN=B}\mu(J,B)|J\cap N|^i.
\end{equation}
Here \(J\) runs over subgroups of \(B\). Take the multiplicative function \(P(U)=|U|^i\) and use \(|J|=|J\cap N|\,|S/N|\) on the left. If \(i\) elements generate \(B/N\), the last sum counts generating lifts of any such tuple by the formula of Gasch\"utz \cite[Section~2.2, (5)]{Brown}. See also \cite[Lemma~2.3 and Section~3.1]{LiLifts}.
With \(B=G/L\), \(N=A/L\), \(S=R/L\), multiplying the left side of \eqref{eq:bouc} by \(e(G)|L|^i\) gives \(F(R)\). Thus the second part of the preceding proof derives exactly the vanishing case we need.

Taking \(e(K)=\mu(K,G)\) in Theorem~\ref{th:layer} gives
\[
 M(G/L)\ \ge\ (1+b^i) M(G/A).
\]
The doubling argument in \cite[Section~3.1]{Li} applies to kernels outside the Frattini subgroup even when the two generator numbers coincide. When the generator number drops, taking \(b=2\) gives a factor strictly greater than two for \(i>0\). The following lemma bounds the number of factors one step has to supply.

\begin{lemma}\label{lem:jump}
Assume that every nonabelian finite simple group is generated by two elements. Suppose \(N\) is a minimal nontrivial normal subgroup of a finite group \(B\). Write \(i=\gen{B/N}\). Then
\[
 i\le \gen B\le i+2.
\]
For abelian \(N\) the upper bound is \(i+1\) and needs no simple-group hypothesis.
\end{lemma}
\begin{proof}
The lower bound follows by projection. Let \(H_0\) be generated by lifts of \(i\) generators of \(B/N\), so \(H_0N=B\).
If \(N\) is abelian, choose \(1\ne x\in N\). All its \(B\)-conjugates are \(H_0\)-conjugates and generate \(N\) by minimality. Thus adjoining \(x\) suffices.

In general choose a minimal nontrivial normal subgroup \(T\) of \(N\). Its \(B\)-conjugates are minimal normal subgroups of \(N\), and together they generate \(N\). Distinct ones commute since their commutator lies in their trivial intersection. Hence any normal subgroup of \(T\) is normal in \(N\), so \(T\) is simple. Adjoin at most two generators of \(T\) to \(H_0\). As \(N\) normalizes \(T\), the resulting subgroup contains every \(B\)-conjugate of \(T\), hence contains \(N\) and equals \(B\).
\end{proof}

\noindent For the simple-group input see \cite[Theorem~1.3]{DVL} and the Lean proof \cite{Axiom}. A stronger bound of \(i+1\) for \(N<B\) follows from Lucchini \cite{Luc}. We give the two-step calculation explicitly to keep the formal proof independent of that stronger bound.

\clearpage
\sect{The lower bound along a chief series}
Return to the minimal disagreement of Section~2. The two-generation theorem is in force. For solvable \(G\) the argument uses only abelian minimal normal subgroups.

\begin{prop}\label{prop:mass}
For each proper normal subgroup \(L\) of \(G\),
\[
 D(L)\ge 2s\bigl(\gen{G/L}\bigr).
\]
\end{prop}
\begin{proof}
Induct downwards among proper normal subgroups. Put \(B=G/L\).
First let \(B\) be simple.

\emph{Cyclic case.} If \(|B|=p\) is prime then \(B\) acts on \(X^L\) and \(Y^L\), which have equal sizes by minimality. Orbits outside the fixed points have size \(p\), so \(p\mid\Delta\). The only coefficients above \(L\) are \(\Delta\) and \(-\Delta\). Hence \(D(L)=2\Delta\ge4=2s(1)\).

\emph{Nonabelian case.} Now \(\gen B=2\). We use the maximal-subgroup argument of Li \cite[Section~3.1, case \(r=2\)]{Li} with a weaker index bound. Every maximal subgroup \(U\) is self-normalizing by simplicity and has index at least three. Its conjugates cannot cover \(B\). There are \(\ip B U\) of them, each of order \(|U|\), and they all contain the identity. Yet every element lies in some maximal subgroup since \(B\) is noncyclic. Hence there are at least two conjugacy classes and at least six maximal subgroups. Each preimage in \(G\) contributes \(-\Delta\) by \eqref{eq:cancel}. As the sum above \(L\) is zero, \(D(L)\ge12\Delta\ge12=2s(2)\).

\emph{Induction step.} Otherwise choose \(L<A<G\) with \(A/L\) minimal normal in \(B\). Set \(i=\gen{G/A}\ge1\) and \(r=\gen B\). By induction \(D(A)\ge 2s(i)\). Lemma~\ref{lem:jump} gives three cases.
\begin{itemize}\setlength{\itemsep}{3pt}
\item If \(r=i\), simply use \(D(L)\ge D(A)\).
\item If \(r=i+1\), Theorem~\ref{th:layer} with \(b=2\) gives the factor \(1+2^i\).
\item If \(r=i+2\), then \(A/L\) is nonabelian and perfect, since its derived subgroup is nontrivial and normal in \(B\). It has no proper subgroup of index at most three. The coset action would give a nontrivial perfect subgroup of the solvable group \(S_3\). Since \([A:A\cap K]=[A/L:(A\cap K)/L]\) for \(K\ge L\), we may take \(b=4\), and we can take exponent \(i+1<r\) in Theorem~\ref{th:layer}. This supplies both factors because
\[
 1+4^{i+1}-(1+2^i)(1+2^{i+1})=2^i(2^{i+1}-3)\ge0.
\]
\end{itemize}
In every case \(D(L)\ge 2s(r)\).
\end{proof}

\noindent Since \(\gen G>k\), the trivial subgroup is proper. We conclude
\[
 2n\ \ge\ D(1)\ \ge\ 2s(\gen G)\ \ge\ 2s(k+1)=2\m.
\]
This proves the reconstruction direction of Theorem~\ref{th:main}.

\clearpage
\sect{Why the bound is sharp}
Take \(r=k+1\) and let \(E=\Fp^r\) act by translation. For every subspace \(U\) of codimension \(j\), put
\[
 c_j=2^{(j-1)(j-2)/2}
\]
copies of \(E/U\) on side \(X\) if \(j\) is even and on side \(Y\) if \(j\) is odd. In particular \(c_0=2\) and \(c_1=c_2=1\). This is the binary construction of Li \cite[(4.1)]{Li}. Compare the elementary abelian Burnside ring relation in \cite[Section~12.1]{Rezk}.

Let \(a(h,j)\) be the number of codimension \(j\) subspaces in \(\Fp^h\), taken as zero outside \(0\le j\le h\). Fix a line. Subspaces containing it correspond to codimension \(j\) subspaces of the quotient. The others project isomorphically to codimension \(j-1\) subspaces there. For each image, the sections of the projection differ by linear maps from a space of dimension \(h-j\) to the line. Hence for \(1\le j\le h\),
\[
 a(h,j)=a(h-1,j)+2^{h-j}a(h-1,j-1).
\]
Since \(a(h,0)=1\), multiplying by \(2^{\binom j2}z^j\) and summing gives
\[
 P_h(z)=\sum_{j=0}^h a(h,j)2^{\binom j2}z^j
       =(1+2^{h-1}z)P_{h-1}(z)
       =\prod_{t=0}^{h-1}(1+2^tz)
\]
for \(h\ge1\), with \(P_0(z)=1\).

A subgroup \(V\le E\) fixes a whole orbit \(E/U\) if \(V\le U\), and otherwise fixes no point of that orbit. If \(V\) has codimension \(h\), count the eligible \(U\) in \(E/V\). The identity \(2^jc_j=2\cdot 2^{\binom j2}\) gives
\[
 |X^V|-|Y^V|=2P_h(-1)=
 \begin{cases}0& V<E,\\2& V=E.\end{cases}
\]
At the trivial subgroup the marks agree, and the sum of the sizes is \(2P_r(1)\). Thus each size is \(s(r)=\m\). All subgroups generated by at most \(k\) elements are proper. Adjoining \(n-\m\) fixed points on each side completes Theorem~\ref{th:main} at every larger size. The same example proves sharpness even within the abelian and solvable classes.

\lead{Six points}
For the classical case \(k=1\) see \cite[Proposition~2.5 and Example~2.7]{LSZ}. Here \(E\) is the Klein four-group. On \(X\) there are two fixed points and one regular orbit. On \(Y\) there is one two-point orbit for each of the three lines. Every nonidentity element fixes exactly two points on each side, but two independent elements together fix two points on \(X\) and none on \(Y\).

\clearpage
\sect{From fixed points to common returns}
A system on \(n\) states assigns a partial bijection to each name in an arbitrary alphabet. A word is a string of names and formal inverses, read from left to right without reduction. A blocked step is a failure. Write \(C(W)\) for the number of states from which every word of the list \(W\) returns to the starting state, each time starting afresh. An isomorphism is one bijection preserving every named transition and its domain.

\begin{theorem}[Reversible moves {\cite[Theorem~7.2, threshold part]{Li}}]\label{th:words}
Let \(k\ge1\). The following universal guarantee holds if and only if \(n<\m\). For every alphabet and every pair of systems on \(n\) states over that alphabet, equality of \(C(W)\) on all lists of at most \(k\) words, each of length strictly less than \(2n^2\), implies isomorphism. For each \(n\ge\m\) there is a counterexample with \(k+1\) permutations even without the length bound.
\end{theorem}
\begin{proof}
We recall the transfer of \cite[Lemmas~2--3, Corollary~4 and Lemmas~7--8]{Reale}. The empty state space is immediate. Take \(0<n<\m\) and two systems with equal test counts.

\emph{Remove the length bound.} Represent a word by its pair of partial permutation matrices over \(\mathbb Q\), with rows indexed by starting states. The span up to length zero has dimension one. If the span stops growing for one step it is stable under multiplication by each signed letter. The ambient dimension is \(2n^2\), so words of length less than \(2n^2\) span the pairs for words of arbitrary length. The count difference is multilinear in the pairs. On each side we sum the coordinatewise product of the diagonals. Expanding one slot at a time preserves arity.

\emph{Remove the arity bound.} Fix any nonempty finite list \(W\). In each system retain the states on which every concatenation of entries of \(W\) and their inverses is defined. On these subsets the entries act as permutations, since any such step leaves another retained state. Every state returning under all entries is retained. For each excluded state on either side choose one failing concatenation \(u\). Concatenate all the words \(uu^{-1}\) so obtained into a single word \(p\). It acts on each side as the identity exactly on the retained subset and is undefined elsewhere.

The one-word test for \(p\) gives equal subset sizes. Take the joint group generated by the paired restricted permutations. For a tuple of length one through \(k\), represent its elements by words in these generators and their inverses. Prefix \(p\) to the first representative. The resulting test counts precisely the common fixed points on the retained subset. Theorem~\ref{th:main} now gives isomorphic actions there, hence equal global fixed counts. These are the original counts for \(W\).

\emph{Recover the systems.} A state's return language consists of the words returning there. Among the finitely many languages on both sides, choose a distinguishing word for each distinct pair. Inclusion--exclusion on these words recovers each language's multiplicity. The language determines the rooted component. A path \(u\) exists exactly when \(uu^{-1}\) returns, and two existing paths \(u,v\) end together exactly when \(uv^{-1}\) returns. Appending letters recovers the transitions. Match equal languages and remove the corresponding isomorphic components in pairs until none remain.

Finally name the \(k+1\) basis translations in Section~6. Any \(k\) words generate a proper subgroup of \(E\), while the \(k+1\) single-letter words have counts \(n-\m+2\) and \(n-\m\).
\end{proof}

\clearpage
\sect{Scope of the formalization}
The earlier five-word guarantee through \(8{,}597\) states used polynomial separation and parity \cite{Reale}. Section~10 of that paper asked for the minimum counterexample size at each arity \(k\ge2\). Li determined these minima and proved rigidity results \cite{Li}. For example, at the first failure each named partial move must be empty on both sides or a permutation on both sides. The classification of equality and near-equality cases lies outside our formalization.

\lead{Statements}
The Lean~4.36.0 files \code{WalksChallenge} and \code{WalksSolution} give six statements and their proofs, respectively, in the namespace \code{Graviterra.Walks}. Both actions use one finite type of states. Transporting either action along any bijection gives the equivalent formulation for two sets of the same size.
\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lp{.64\linewidth}@{}}
\toprule
Declaration & Mathematical content\\
\midrule
\code{layer\_growth} & Theorem~\ref{th:layer}, allowing also \(b=0\).\\
\code{exact\_abelian} & Theorem~\ref{th:main} for abelian groups.\\
\code{exact\_solvable} & Theorem~\ref{th:main} for solvable groups.\\
\code{exact\_marks} & The uniform guarantee in Theorem~\ref{th:main} and its converse.\\
\code{exact\_threshold} & Theorem~\ref{th:words}, with a bound on each word separately.\\
\code{permutation\_witness} & The two padded counts in Section~7, also for \(k=0\).\\
\bottomrule
\end{tabular}
\end{center}

The construction in \code{WalkAbelian} uses an elementary abelian group. The exported threshold statements express failure of a universal guarantee and do not specify the witness group. The M\"obius estimate in the abstract follows by specializing \code{layer\_growth}.

\lead{Where classification enters}
The proof of the quotient estimate is split between \code{WalkLift} and \code{Weighted}. The induction is in \code{WalkMass}. Only the general results \code{exact\_marks} and \code{exact\_threshold} use the generation theorem for simple groups. A Mathlib-only version states this input as a hypothesis. In the full project \code{WalkComplete} discharges it with the Axiom Math theorem \code{CFSGCorollary.exists\_closure\_pair\_eq\_top} \cite{Axiom,CFSG}.

\lead{Verification and availability}
The Mathlib-only solution passed fresh Lean kernel replay and local comparison with Lean, Nanoda and con-ron. The full solution compiled and its own declarations passed targeted kernel replay with imported dependencies. This used cached classification modules. The local cache lacks a transitive dependency needed for the full comparison export, so that check remains open. The six full solution theorems report only propositional extensionality, classical choice and the quotient axiom. The \href{https://github.com/graviterra/mathematics/tree/0cfb8cd6b4b7cef361c4bd56cced8cbd88740d1e/preprints/reversible-reconstruction/2027-01-02/evidence}{verification records} identify the proof sources and the scope of each check.

\lead{Research credit and AI use}
Michael J Reale and ChatGPT Astra, an AI system, collaborated on the present research. Reale directed the work at Graviterra and maintains the Lean formalization. Astra also contributed to the mathematical search and Lean proofs in the earlier study of reversible moves \cite{Reale}. OpenAI Codex (GPT-6) contributed to proof development, Lean implementation, literature comparison, verification and drafting. We make no claim of priority for the formalization.

\clearpage
\renewcommand{\refname}{\color{ink}References}
\phantomsection

\end{document}